\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=399pt,textheight=636pt,hcentering,top=75pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,graphicx,booktabs,microtype,xurl,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{hyperref,bookmark}
\definecolor{sea}{HTML}{00596A}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,pdfauthor={Brian Mingus},pdftitle={Imitating Randomness with Pseudorandomness: A Restricted Analogue of P versus NP}}
\newcommand{\diagram}[2]{\begin{figure}[!htbp]\centering\includegraphics[width=\linewidth]{#1.pdf}\caption{#2}\label{fig:#1}\end{figure}\par}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ind}{\mathbf{1}}
\newtheorem{theorem}{Theorem}
\title{\bfseries\Large Imitating Randomness with Pseudorandomness\\[4pt]\large A Restricted Analogue of P versus NP}
\author{Brian Mingus\\[2pt]\small Cognatory, LLC\\[-1pt]\small \href{mailto:brian@cognatory.com}{\texttt{brian@cognatory.com}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Bogdanov, Papakonstantinou and Wan asked whether an explicit binary pseudorandom generator can save a constant fraction of the random bits against branching programs that choose their reads adaptively. I give a construction that appends linearly many bits to a uniform seed. For any fixed linear read budget, the generator tolerates a linear number of bits of working memory while keeping the distinguishing advantage exponentially small. The program may read the seed itself. The proof uses a short record of each run to divide it into two checks, each of which misses many input positions. A polynomial identity then bounds the correlation with every nonempty parity of the appended bits. I formalize the binary bound in Lean 4. Within the same resource limits, a reader can verify the first appended bit exactly given a certificate, yet without one its prediction advantage on a uniform seed is exponentially small.
\end{abstract}

\section{A binary rule for extending a seed}\label{sec:rule}
Suppose a reader sees a uniform seed and \(b\) extra bits. The extra bits
come either from a known function of the seed or from \(b\) independent
fair coin tosses. A reader who can evaluate the function can check for
an exact match. A match is certain in the first case and has probability
\(2^{-b}\) in the second. How much time and memory does the reader need
to distinguish the two cases?

In 2012, Bogdanov, Papakonstantinou and Wan~\cite{1} asked whether we can
save a fixed fraction of the random bits when an observer chooses which
bits to read and reread. Their construction for adaptive readers
required a large alphabet. They asked for any positive constant saving
over a binary alphabet.

\paragraph{Two symbols suffice.}
I give a binary rule that appends a number of bits proportional to the seed
length. For any fixed linear read budget, I can let memory grow linearly and
still keep the observer's advantage exponentially small. The key is to split
each run into two groups of steps that each miss many positions.

A limited reader can check a written calculation of the first extra bit.
Without the calculation it can barely beat chance (Section~\ref{sec:discussion}). The bit is
computable in polynomial time. P versus NP remains open.

\subsection{How to make the extra bits}
For a seed of \(m\ge9\) bits, let \(n\) be the largest power of two at most \(m/9\).
Take four consecutive \(n\)-bit words \(u_1,u_2,v_1,v_2\), then a \(5n\)-bit mask
\(z\). Leave the seed intact. Any bits beyond the first \(9n\) are unused. Read the four words
as polynomials with binary coefficients, lowest coefficient first. Multiply
over \(\F\), where \(1+1=0\), and shift the result along the mask. Each
new bit is the parity of the selected mask bits,
\[
 H=u_1u_2v_1v_2=\sum_j H_jT^j,\qquad
 F_i=\bigoplus_{j:H_j=1}z_{i+j}\quad(0\le i<b\le n).
\]
\diagram{window}{A four-bit example. Each filled dot selects one mask bit.
An odd number of selected ones gives 1. Shifting the same pattern one place per row gives
\(1,1,1,0\). The diagram shows the first 16 mask bits.}
In Fig.~\ref{fig:window} the four words are \(1101,1110,1010,1001\) in that order. The first
row selects positions \(0,2,3,4,6,8,9,10\). Seven of those bits are 1.
The last four mask bits play no role in this example.

\paragraph{Size of the guarantee.}
For \(m\) reads, \(18\cdot2^{1870}\) seed bits suffice. The proof gives no
guarantee at the scale of the example.

\section{What can the observer learn?}\label{sec:theorem}
A \emph{branching program} reads one bit at each step. The step number and
current state determine the address. The bit at that address determines
which of two transitions to take. Width \(2^s\) means that \(s\) bits record
the current state. The program can choose a new address at every step,
including one it has read before.

\begin{theorem}\label{thm:binary}
Fix a positive integer \(K\). There are integers \(m_0\ge C\ge2\)
with the following property. For any seed length \(m\ge m_0\), let
\(b=\lfloor m/C\rfloor\).
Let \(X\) be a uniform \(m\)-bit seed, \(F(X)\) the \(b\) appended bits, and
\(U\) an independent uniform \(b\)-bit string. Give a program \(A\) at most
\(Km\) reads and \(b+1\) bits of state. Let 1 mean that
\(A\) reports that the extra bits came from the rule. Then
\begin{equation}
 \left|\Pr[A(X,F(X))=1]-\Pr[A(X,U)=1]\right|\ \le\ 2^{-2(b+1)} .
 \label{eq:main}
\end{equation}
Only reads of the four data words count. The program may be chosen
separately for every mask, unused seed suffix and proposed string
of extra bits.
\end{theorem}
The left side of (1) is the \emph{distinguishing advantage}. The reader
can use the mask, unused bits and proposed tail without spending reads
or state bits. Fixing
and then averaging independent random coins gives the same bound for
a randomized observer.

I first bound the correlation between the program's answer and the parity
of any nonempty selection of extra bits. I then use those bounds to handle
a test of the entire string.

\subsection{Why adaptivity is the difficulty}
Write \(W=(u_1,u_2,v_1,v_2,z)\). For any nonzero \(b\)-bit string \(\lambda\),
interpret \(\lambda\) as a polynomial too. The bits set to 1 in \(\lambda\)
select outputs to add modulo two. The sign of this parity is
\[
 f_\lambda(W)=(-1)^{\lambda\cdot F(X)}
             =(-1)^{\langle z,H\lambda\rangle}.
\]
The inner product pairs each mask bit with the corresponding coefficient
of \(H\lambda\) and sums modulo two. When the four words are nonzero,
\(H\lambda\ne0\), so averaging over the mask cancels the sign. But the program sees the mask \emph{before} choosing any address.
Its acceptance bit \(P(W)\) can depend on the very bit of the mask
that would cancel the sign.

\paragraph{The estimate to prove.}
For an integer \(k\ge1\), choose
\[
 d=k+4,\qquad D=2^d,\qquad n=D^{81}B,\qquad B\ge D^4 ,
\]
where \(B\) is an integer. For at most \(kn\) data reads and \(B\) bits of state,
I will show that for every \(1\le b\le n\) and \(\lambda\ne0\),
\begin{equation}
 \left|\E_W P(W)f_\lambda(W)\right|\le 2^{1-4B}.
 \label{eq:parity}
\end{equation}
Here \(W\) is uniform. The unused seed bits and the candidate string
are fixed. The program is still allowed to depend on \(z\). To control that dependence,
I describe one run by two checks, each blind to many input bits.
Related partitions appear in Beame, Jayram and Saks~\cite{bjs} and in
the 2012 construction~\cite{1}. Here the reader's path determines the split.

\paragraph{How to split a run.}
Pad the run to \(kn\) steps. Split it into \(r=D^4\) intervals of length
\(t=kn/r\). A position \(j\) is visited if the program reads bit \(j\)
of \emph{any} of the four words. Colour each interval independently black
or white. A position visited in \(a\) intervals escapes black with probability
\(2^{-a}\). Since the average \(a\) is at most \(k\), convexity gives at least
\(n2^{-k}=16L\) missed positions in expectation for each colour, where
\(L=n/D\).

\section{One short record per run}\label{sec:record}
We need a colouring in which each colour misses many positions. We
also need to recover that colouring without replaying the entire run.

\paragraph{Existence.}
Changing one interval's colour changes either count by at most \(t\).
The Efron--Stein inequality~\cite{con} bounds each variance by \(rt^2\le L^2\).
Some colouring has sum of squared deviations at most \(2L^2\).
For this colouring each colour misses at least \(8L\) positions.

\paragraph{A short description.}
Sample \(\ell=D^2B\) positions uniformly with replacement and put
\(\eta=DB\). For each interval, mark the sample slots it visits. Using
only these marks, choose a colouring in which each colour misses at least
\(4\eta\) slots. Break ties in a fixed order. If none qualifies, use a fixed
fallback. Discard the run if either colour misses fewer than \(L\)
actual positions.

For a fixed run, colouring and colour, let \(q\) be the missed fraction of
positions. The missed sample count \(Z\) is binomial. Bernstein's inequality~\cite{con} gives
\[
 \Pr\{|Z-\ell q|>3\eta\}
 \le 2\exp\!\left(\frac{-9\eta^2}{2\ell q(1-q)+2\eta}\right)
 \le 2^{-6B},
\]
since \(4\eta\le\ell\) and \(\eta^2=B\ell\). With all estimates accurate, \(8L\)
actual misses give at least \(8\eta-3\eta\) missed slots, so some colouring
qualifies. Conversely \(4\eta\) missed slots imply \(\ell q\ge\eta\), hence at
least \(L\) actual misses. A union bound over \(2^{r+1}\) choices costs
at most \(2^{-4B}\), since \(r\le B\). Averaging over runs fixes a single
sample with at most that fraction discarded.

\diagram{record}{Each circle is a state at an interval boundary. A dot records a visit.
Here only white intervals visit the first sample position and only black intervals visit
the second. The marks determine which intervals each check must replay.}

\paragraph{Replay.}
Record all boundary states and the sample marks (Fig.~\ref{fig:record}). This takes
\[
 B(r+1)+r\ell\le h,\qquad h=D^7 B.
\]
Given a proposed record, the black check \(R\) replays just the black
intervals from their recorded starting states. It verifies their final
states, marks and at least \(L\) misses. The white check \(S\) does
the same for white. Both verify the initial state and acceptance.
If both pass, induction over intervals forces the actual states and marks.
Each retained accepting run therefore passes exactly one record.
All other runs pass none.

\paragraph{What a check cannot see.}
For each successful check choose \(L\) missed positions by a fixed rule.
Flip bits in the first two words at positions missed by black. The black
check and its chosen set stay unchanged, since a first differing read
would have to visit a missed position. The white check enjoys the same
invariance for the last two words. The two missed sets may even be disjoint.

\section{The cancellation of sixteen signs}\label{sec:cancellation}
The two checks can interfere. A flip invisible to black can change what
white reads, and conversely. I remove both checks before averaging over
the mask.

Fix a record. Its contribution to (2) is \(\mu=\E_W RS f_\lambda\).
Draw four independent uniform \(h\)-subsets \(a,b',c,e\) of the \(n\) positions.
Write \(W_{ab'}^{ce}\) for the result of flipping them in the four words,
respectively, and omit indices for unchanged words. Put
\[
 J=\binom nh,\quad \pi=\binom Lh/J,\quad
 R_{ab'}=R\,\ind[a,b'\subseteq\mathcal U],\quad
 S_{ce}=S\,\ind[c,e\subseteq\mathcal V],
\]
where \(\mathcal U,\mathcal V\) are the two chosen sets. A failed check has weight
zero. At fixed \(W\), the mean product of these weights is \(\pi^4 RS\).
Each weight survives its own flips, even on failure, since a second flip
undoes the first. Substitute \(W_{ab'}^{ce}\) for the uniform \(W\), then undo
each check's own flips.
This gives
\[
 \pi^4\mu=\E_{W,a,b',c,e}\,
 R_{ab'}(W^{ce})\,S_{ce}(W_{ab'})\, f_\lambda(W_{ab'}^{ce}).
\]
For fixed \(W\), the first weight factors into two indicators, one independent
of \(a\), the other of \(b'\). The second weight similarly splits for \(c,e\).
Apply Cauchy--Schwarz once per variable~\cite{2,raz}. At each step, average first
over that variable, bound its independent factor by one, then expand the
square with two independent copies. Jensen's inequality averages over \(W\).
Writing \(b_0,b_1\) for the copies of \(b'\), we obtain
\[
 \pi^{64}|\mu|^{16}\le
 \E\!\!\prod_{i,j,p,q\in\{0,1\}}\!\! f_\lambda(W_{a_i b_j}^{c_p e_q}) .
\]
\diagram{corners}{The four small squares correspond to the four choices of \(a_i,b_j\).
Each contains the four choices of \(c_p,e_q\). Multiplying the sixteen signs cancels all
four original words and keeps the same mask \(z\).}

Each variable enters the polynomial product linearly. Identify each set
with its indicator polynomial. The product of the sixteen signs in Fig.~\ref{fig:corners} is therefore
\[
 (-1)^{\langle z,\,(a_0+a_1)(b_0+b_1)(c_0+c_1)(e_0+e_1)\lambda\rangle}.
\]
The polynomial has degree below \(5n\). Distinct sets have a nonzero polynomial
difference. Since \(\F[T]\) has no zero divisors and \(\lambda\ne0\), averaging
over \(z\) gives zero unless some pair of sets coincides. The union bound gives
\(\pi^{64}|\mu|^{16}\le4/J\), since each pair coincides with probability \(1/J\).

\paragraph{Adding the records.}
Since \(8h\le L\), each factor of \(\pi\) is at least \(7/(8D)\).
Thus \(\pi^4\ge2^{-(4d+1)h}\) and \(J\ge(n/h)^h=2^{74dh}\). As \(d\ge5\)
and \(h\ge4B\), these imply
\[
 |\mu|\le\pi^{-4}(4/J)^{1/16}\le2^{-2h},\qquad
 2^h\!\cdot 2^{-2h}+2^{-4B}\le 2^{1-4B}.
\]
The last sum covers every record and the discarded runs, proving (2).

\section{How many random bits can we save?}\label{sec:guide}
Fix the unused seed bits. Write \(P_s(W)\) for acceptance given candidate
\(s\in\bits^b\). The signed difference in (1), conditional on the fixed bits, is
\[
 2^{-b}\sum_s\E_W P_s(W)\big(2^b\ind[F(X)=s]-1\big)
 =2^{-b}\sum_s\sum_{\lambda\ne0}(-1)^{\lambda\cdot s}
      \E_W P_s(W)f_\lambda(W).
\]
The equality uses the Fourier expansion of the indicator~\cite{four}. For \(b\le B\),
(2) bounds the absolute difference by
\[
 \Delta=(2^b-1)2^{1-4B}\le 2^{-2B}.
\]
The same bound holds after averaging over the unused bits.

\paragraph{Every sufficiently large seed length.}
Take \(k=18K\), \(D=2^{k+4}\), \(C=18D^{81}\) and \(m_0=18D^{85}\).
For \(m\ge m_0\) the chosen power of two satisfies \(9n\le m<18n\).
Now \(B=n/D^{81}\) is integral, \(B\ge D^4,\ Km\le kn\) and
\(b=\lfloor m/C\rfloor<B\), so \(b+1\le B\).
This proves Theorem~\ref{thm:binary}.

\paragraph{The 2012 question.}
For a requested output of \(M\) bits and a budget of \(aM\) reads, use
\(K=2\lceil a\rceil\) for fixed \(a>0\). With the corresponding \(C\), take
\[
 0<\rho\le\frac1{C+1},\qquad m=M-\lfloor\rho M\rfloor .
\]
For \(M\ge2m_0\), \(m\ge M/2\ge m_0\) and \(Km\ge aM\).
As \(m/C\ge\rho M\), we have \(m+b\ge M\) and \(b+1\ge\rho M\).
Truncate to \(M\) bits. A test can ignore the rest, and truncation preserves
uniformity. This saves \(\lfloor\rho M\rfloor\) bits at width \(2^{\rho M}\) and advantage
at most \(2^{-2\rho M}\). Generation costs \(O(m^2)\) bit operations. Taking
\(\rho=1/(2m_0)\) covers shorter lengths too. There the saving rounds to zero,
so return the seed. The saving is a positive fraction that depends on the read budget.
The fraction proved here is smaller than the one percent example in~\cite{1}.

\section{What the proof checkers verified}\label{sec:checks}
I formalized the bound in~\eqref{eq:main} both directly on bits and in
PaperLib~\cite{3}. The comparison statements formalize the question
posed in prose in~\cite{1}. The Lean proof counts all \(2^b\) selectors.
The sharper estimate for \(\Delta\) omits the empty selector. That refinement,
the conversion to output length, the argument for independent random coins
and the certificate analysis in Section~\ref{sec:discussion} are proved in the text.

\paragraph{Statements.}
I used
\href{https://github.com/leanprover/lean4/releases/tag/v4.36.0}{Lean~4.36.0} and the tests described in~\cite{review}. The command \href{https://github.com/mingusb/imitating-randomness/blob/c83c802daf7e7c3b25ee34aa3337bf280ac9aa43/proof/verification/replay.txt}{\mbox{\texttt{lake comparator --paranoid}}} checked the proof with separate definitions
and as a single file against four separately fixed statements. Lean's default and paranoid kernels, lean4lean,
nanoda, con-leche and con-ron accepted both. Separate \href{https://github.com/mingusb/imitating-randomness/blob/c83c802daf7e7c3b25ee34aa3337bf280ac9aa43/proof/verification/crosscheck.txt}{\texttt{--compare} runs} of con-leche
and con-ron confirmed all four matches.

\paragraph{Replay.}
\texttt{leanchecker} and lean4lean replayed the module. Two builds on the same host gave
identical proof exports. All imported axioms come from Lean's \texttt{Init}. Each theorem uses only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. The \href{https://github.com/mingusb/imitating-randomness/tree/c83c802daf7e7c3b25ee34aa3337bf280ac9aa43/proof/verification}{logs and audit} record 13 pinned libraries and 43 direct PaperLib references.
The \href{https://github.com/mingusb/imitating-randomness/blob/c83c802daf7e7c3b25ee34aa3337bf280ac9aa43/proof/BinaryStretch.lean}{Lean source}
and \href{https://github.com/mingusb/imitating-randomness/tree/c83c802daf7e7c3b25ee34aa3337bf280ac9aa43/proof}{instructions for reproducing the checks}
are available on GitHub.

\section{Checking and predicting the first bit}\label{sec:discussion}
The distinction between solving a problem and checking a proposed
solution motivates the P versus NP question~\cite{4}. Here the decision
problem is whether \(F_0=0\). Polynomial multiplication puts it in P.
The separation arises when the checker and the predictor have the same
limits on reads and working memory.

Take any fixed integer \(K\ge13\) in Section~\ref{sec:guide}. With \(Km\) bit reads and \(b+1\)
bits of state, a reader can check a written calculation exactly. Without it,
the reader can barely beat chance. Every certificate read counts.

\paragraph{Without a certificate.}
For a prediction \(g\), apply (2) to the indicators of \(g=0\) and \(g=1\), then subtract. On uniform seeds,
\[
 \left|\Pr[g=F_0]-\tfrac12\right|
 =\tfrac12\left|\E(-1)^{g+F_0}\right|\le 2^{1-4B}.
\]
\paragraph{How much must a checker read?}
Give it a fixed-length read-only certificate. For each
fixed certificate \(c\), its acceptance bit \(V_c\) vanishes when \(F_0=1\).
So \(\Pr[V_c=1]=\E[V_c(-1)^{F_0}]\le2^{1-4B}\) by (2), with dummy
reads for \(c\) and the free mask.

On each yes input let \(r\) be the fewest distinct certificate bits inspected
in an accepting run. A uniform certificate follows that run with probability at least
\(2^{-r}\). A zero word forces \(F_0=0\), otherwise the bit is fair. Thus
\(\Pr[F_0=0]>1/2\). Averaging over \(c\) gives
\[
 2^{-t}\Pr[r\le t,F_0=0]\le 2^{1-4B},\qquad
 \Pr[r\le t\mid F_0=0]<2^{t+2-4B}.
\]
Take \(t=2B\). Almost every yes input requires linearly many distinct certificate
bits, since \(B\) grows linearly with \(m\). Taking \(t=4B-2\) forces length at least \(4B-1\).

\subsection{A linear number of reads suffices}
Put \(a=\lceil n^{1/4}\rceil,\ h=a^3,\ q=4a\). Pad each word to \(ah\)
bits. Split it into \(a\) chunks \(C_i(T)\) of \(h\) bits and write it as
\(A(T^h,T)\), where \(A(X,T)=\sum_{i<a}X^i C_i(T)\).
Use Toom--Cook evaluation points~\cite{toom}.
For the four words the certificate gives, for each \(0\le j<q\),
\[
 \underbrace{A_1(T^j,T),\ldots,A_4(T^j,T)}_{\text{four evaluations}},
 \qquad \underbrace{P_j(T)}_{\text{their product}},\qquad
 \underbrace{G_j(T)}_{\text{coefficient of }X^j\text{ in }\prod_i A_i}.
\]
Check the evaluations against the input, multiply each group of four to
check \(P_j\), then check \(\sum_{i<q}T^{ij}G_i=P_j\) for every \(j\). The polynomial
\(\sum_{i<q}X^iG_i-\prod_{\nu=1}^4 A_\nu\) has degree below \(q\) in \(X\).
Its \(q\) distinct roots \(1,T,\ldots,T^{q-1}\) in the field of rational functions
\(\F(T)\) force it to vanish. Substituting \(X=T^h\) recovers the true
product \(H=\sum_i T^{ih}G_i\). Pair it with the mask, one \(G_i\) at a time.
Accept just when the parity is zero. Only the true calculation passes all comparisons.

\paragraph{Why the reads fit.}
In either evaluation check, read coefficient \(t\) of all chunks
together. Chunk \(i\) contributes at \(t+ij<t+q^2\) in row \(j\). No later bit
affects position \(t\). Compare that position in all rows, slide the buffers and
flush the tails at the end. The buffers use \(O(q^3)\) bits and each product
uses \(O(h+q^2)\).

Each evaluation, product and coefficient takes \(h+4a^2,\ 4h+16a^2,\ 4h\)
bits respectively, with zero padding. Read each of the \(48a^4+128a^3\)
certificate bits twice, each data bit once and at most \(4hq\) mask bits.
The total is \(4n+112a^4+256a^3=(116+o(1))n\) reads.
Since \(13m\ge117n\), both this and \(O(n^{3/4})\) state bits fit for large \(m\).

\paragraph{Why read twice?}
The checker above fixes all addresses before seeing the seed or
certificate. For any exact checker with this restriction, colour its
full schedule~\cite{bjs} as in Sections~\ref{sec:theorem} and~\ref{sec:record},
padding it to \(kn\) steps.
Fix all \(r+1\) boundary states
and the values of the \(c\) proof positions read by both colours. Each
colour checks if \emph{some} assignment to its private positions realizes its
intervals. Require start and acceptance as before. The private choices are
disjoint, so passing both gives a valid certificate. Thus \(RS=RS(-1)^{F_0}\).
Each check ignores its fixed missed set. Write \(h_0=D^7 B\) for the subset size in
Section~\ref{sec:cancellation}. Its cancellation bound applies to each fixed
choice, giving \(\E RS\le2^{-2h_0}\). Covering all yes inputs gives
\[
 \tfrac12<2^{c+B(r+1)-2h_0}.
\]
Since \(B(r+1)\le h_0\), at least \(h_0\) distinct certificate positions
must be read twice or more.

\paragraph{What changes if addresses are adaptive?}
Replace each twice-read proof bit by four cells \(A,B,P_0,P_1\). On the
first visit use \(x=A\) and require \(P_x=0\). On the second use \(y=B\)
and require \(P_{1-y}=1\). If \(x\ne y\), one cell would have to be both
0 and 1. If they agree, the two marker cells are distinct. Each accepting run
now reads every cell once. A rejecting run may read a marker twice.
The four cells double the number of certificate reads. The total is at most
\(4n+208a^4+512a^3=(212+o(1))n\), which fits \(Km\) for any fixed
\(K\ge24\) and large \(m\). Thus a linear number of distinct proof bits is
unavoidable, but revisiting them on accepting runs is a feature of the fixed schedule.

\clearpage\section{Scope of the separation}\label{sec:limits}
The extra bits contain no new randomness once the seed is known.
An unrestricted reader can recompute them and accept exactly on a
match. Its advantage is \(1-2^{-b}\). For the very same pair of
distributions, the advantage under the limits of Theorem~\ref{thm:binary}
is at most \(2^{-2(b+1)}\). The difference comes entirely from the cost
of using the information in the seed.

This also explains why the certificate in Section~\ref{sec:discussion}
helps. The certificate exposes intermediate products that the reader
can verify in a small working space. Polynomial time already suffices to compute the products directly.
Reducing the sufficient
seed length alone would give no guarantee against a reader with enough
resources to multiply the four polynomials.

\paragraph{Funding.} This work received no external funding.
\paragraph{Competing interests.} The author declares no competing interests.

\pdfbookmark[1]{References}{sources}

\end{document}